\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  10pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.8in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={A candidate proof of the fixed-Cartan root property for c-vectors},
  pdfauthor={Jason Turner},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A candidate proof of the fixed-Cartan root property for
c-vectors}
\author{Jason Turner}
\date{18 November 2026}

\begin{document}
\maketitle

\begin{abstract}

We present a candidate proof that every c-vector of a skew-symmetrizable
cluster pattern with principal coefficients is a root of the Kac--Moody
root system associated with the Cartan companion of the initial exchange
matrix. The argument constructs finite directed-girth covers and
compares their classical scattering data with those of auxiliary seeds
carrying marked vertices. This is a working draft; its technical steps
and cited identifications require independent specialist verification.
No priority claim is made.
\end{abstract}

\section{1. Introduction and
conventions}\label{introduction-and-conventions}

Let \(B=(b_{ij})\) be an integral skew-symmetrizable \(r\times r\)
matrix: positive integers \(d_i\) exist for which
\(D=\operatorname{diag}(d_i)\) satisfies \(DB=-B^TD\). Its Cartan
companion \(A=A(B)\) has diagonal entries \(2\) and off-diagonal entries
\(a_{ij}=-|b_{ij}|\). Let \(\Delta(A)\) be the ordinary root system of
the associated symmetrizable Kac--Moody algebra, identified with a
subset of \(\mathbb Z^r\) using its simple roots. Both real and
imaginary roots are included. The initial c-matrix is the identity;
later c-matrices belong to the principal-coefficient cluster pattern
obtained by mutation from B.

\textbf{Candidate assertion.} For every such B and every vertex of its
cluster pattern, each column \(c\) of its c-matrix belongs to
\(\Delta(A(B))\). The Cartan matrix is fixed at the initial seed; it is
not the Cartan companion of a mutated seed or a transposed Cartan
matrix.

Nakanishi and Stella formulated this statement as Conjecture 2.3 in
their 2014 paper, explicitly attributing the conjecture to joint work
with Andrei Zelevinsky {[}NS, §2.3, p.~8{]}. Their finite-type result is
Theorem 1.3; Section 2.5 also presents previously known acyclic
skew-symmetrizable and general skew-symmetric cases, Theorems 2.15 and
2.16, respectively. The analogous statement for d-vectors fails in
general {[}NS, §2.3{]}. Searches for this draft have not located a proof
or disproof of the identical general assertion; this is not a
determination of the present status or a claim of novelty.

The positive cone \(\mathbb Z_{\ge0}^r\) consists of nonnegative integer
vectors, \(h(n)\) denotes their coordinate sum, and
\(\operatorname{prim}(n)\) is the primitive lattice vector on
\(\mathbb R_{>0}n\). Put \(\Omega=DB\). An arrow \(i\to j\) has
\(b_{ij}<0\). For \(\theta\) in the real dual of the root lattice,
\(\theta(n)\) denotes evaluation. The root assertion is not an assertion
that the vector is a Schur root.

For completeness, we specify the c-matrix convention. Write
\([x]_+=\max(x,0)\). From an initial pair \((B,I_r)\), mutate at \(k\)
by

\[b'_{ij}=\begin{cases}-b_{ij},&i=k\text{ or }j=k,\\ b_{ij}+[b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+,&\text{otherwise},\end{cases}\]

\[c'_{ij}=\begin{cases}-c_{ij},&j=k,\\ c_{ij}+c_{ik}[b_{kj}]_+ +[-c_{ik}]_+b_{kj},&j\ne k.\end{cases}\]

Here both right sides use the pre-mutation matrices. The second formula
is the componentwise tropical coefficient mutation; no prior choice of a
sign for a column is needed to define it. Sign coherence, known for
skew-symmetrizable cluster patterns, says each column has one weak sign.
It is used only in the endpoint that relates a c-column to a positive
wall normal. Unimodularity follows by induction from the equivalent
sign-coherent column mutation: at each step one column is negated and
the others are changed by integral multiples of it.

For the root arguments, a generalized Cartan matrix A has diagonal
entries 2, off-diagonal entries nonpositive integers, and symmetric zero
pattern. It is symmetrizable if some positive diagonal matrix makes it
symmetric. Its simple reflection is \(s_i(x)=x-(Ax)_i e_i\). A positive
root has nonnegative simple-root coordinates and connected support. The
fundamental imaginary region consists of nonzero nonnegative integral
vectors with connected support and all Cartan row evaluations
nonpositive. Every vector in that region is a positive imaginary root,
and every positive imaginary root is Weyl-conjugate to one in that
region; see {[}Kac80, §1.3{]} or {[}Kac, Chapter 5{]}. In particular, an
integral primitive point on an imaginary-root ray is again a root: the
same integral Weyl word sends it to the region. A positive real root is
a Weyl translate of a simple root and is primitive because the simple
reflections are integral unimodular.

\paragraph{External inputs.}
The argument uses the following results. For a symmetrizable generalized
Cartan matrix, roots are stable under its Weyl group; positive roots have
connected support; and positive imaginary roots are the positive Weyl
translates of the nonzero nonnegative integral vectors with connected
support and nonpositive Cartan row evaluations {[}Kac80, \S1.3,
Propositions 1.1--1.2{]}. For reducible Cartan matrices, apply these
statements to the connected component containing the support. Real roots
are Weyl translates of simple roots.
For an ordinary finite acyclic quiver over a finite field, the dimension
vector of an indecomposable representation is a positive root of its
underlying symmetric Cartan matrix {[}Kac80, \S2.4, Theorem 1(a){]};
absolute indecomposability is not required. Over characteristic zero,
the positive part of a symmetrizable Kac--Moody algebra has its
Chevalley--Serre presentation {[}GK, Theorem 2{]}. For skew-symmetrizable
cluster patterns, column sign coherence holds, the principal \(C\)- and
\(G\)-matrices are integral unimodular, and \(G_t^TDC_t=D\)
{[}NII, Theorem 3.4 and Proposition 2.3(a){]}. The cluster scattering
diagram, its incoming walls and cluster facets, and the faithful actions
and local-factor identifications used below are the cited results of
{[}NII, Theorems 5.27 and 6.13(a){]} and {[}NIII, Propositions 1.8, 1.9
and 2.19, Lemma 2.11, Definition 3.11 and Theorems 3.10 and 3.12{]}.

Invariant covering projections have a close antecedent in Mandel--Qin
{[}MQ, Appendix A, especially Lemma A.5{]}. Their Theorem A.7 gives a
positive containment under its stated covering, symmetry and lattice
hypotheses; it is not an equality of the projected and downstairs
diagrams. The construction below proves the required invariant Lie
identity directly and does not invoke that containment or identify its
lattice conventions with ours. Bridgeland {[}Br, §11.7{]} corrects an
earlier higher-rank argument; we do not invoke the withdrawn proof of
his former Lemma 11.4.

The proposed strategy constructs at each finite height a reference
element by projecting invariant scattering data from an ordinary quiver
whose short induced subquivers are acyclic. A finite-field Hall argument
relates local coefficients to semistable objects. A second comparison
uses auxiliary vertices indexed by strongly constrained positive
degrees. Uniform induction on height transfers the root-ray property
from the reference to the cluster element. The endpoint reads a c-facet
coefficient before truncating the action. The projections are distinct:
the cover projection is a Lie homomorphism only on invariants; the
marked map is defined on the full positive Lie algebra.

\section{2. Finite-dimensional scattering algebra and the input
coordinates}\label{finite-dimensional-scattering-algebra-and-the-input-coordinates}

Fix integral \(D=\operatorname{diag}(d_i)>0\) with \(\Omega=DB\)
alternating and \(N=\mathbb Z^r\). Positive degrees are
\(n\in\mathbb Z_{\ge0}^r\setminus\{0\}\); \(h(n)=\sum_i n_i\). ``Generic
on \(n^\perp\) through \(H\)'' means \(\theta(n)=0\) and
\(\theta(a)\ne0\) for every positive a with \(h(a)\le H\) not parallel
to n.~At a fixed height H use the finite nilpotent graded Lie algebra
with basis \(X_n\) up to H, bracket \([X_a,X_b]=\Omega(a,b)X_{a+b}\)
(zero beyond H), and its BCH group. All classical Lie algebras here are
over \(\mathbb Q\). We write \(\Omega(a,b)=a^TDBb\), use BCH for the
Baker--Campbell--Hausdorff group, and let \([X_n]F\) denote the coefficient
of \(X_n\) in a Lie element \(F\). A degree is mixed if at least two
coordinates are nonzero. For any
\(\theta\in N^*_{\mathbb R}\), \(g=g_+(\theta)g_0(\theta)g_-(\theta)\)
has unique sign factors supported in \(\theta>0\), \(\theta=0\), and
\(\theta<0\): determine each next homogeneous degree from the previous
ones; at the top unknown degree the BCH expression adds the three
coordinates, only one of which can occur. Define \(p(n)=\Omega(-,n)\)
and \(I_n(g)=[X_n]\log g_0(p(n))\). The map \(g\mapsto (I_n(g))_n\) is
triangular with the identity on every associated homogeneous layer,
hence polynomially invertible at finite height.

Within the \(p(n)\)-neutral Lie algebra projection to the n-ray is a Lie
homomorphism to an abelian Lie algebra: if \(a+b=kn\) and
\(\Omega(a,n)=0\), then \(\Omega(a,b)=0\). Thus for
\(\theta\in n^\perp\) sufficiently close to \(p(n)\) avoiding other
walls to this cutoff and keeping all strict earlier signs,
\([X_n]\log g_0(\theta)=I_n(g)\). Namely factor the old neutral group
again by this small perturbation; along n the positive and negative
refined factors project trivially. This is valid at central as well as
nonsingular directions. Genericity on a given target ray only excludes
the finitely many nonparallel integral degrees under consideration.

Define \(C_{B}\) by the input
\(H_i=\sum_{k\ge1}\frac{(-1)^{k-1}}{d_i k^2}X_{ke_i}\) on the i-th
simple ray, 0 at all mixed grades. These are the ordinary cluster
scattering inputs: \href{https://arxiv.org/pdf/2111.00800}{Nakanishi
III, (1.4), (1.7)--(1.8), Lemma 3.8, Theorem 3.12}. In his convention
\(b_{ij}=\{\delta_i e_i,e_j\}\). Taking M a common multiple of the
\(d_{i}\), \(\delta_i=M/d_i\) and \(\{\ ,\ \}=\Omega/M\), the Lie map
\(X_n^{\mathrm{Nak}}\mapsto X_n/M\) sends the standard simple-ray
logarithm multiplied by \(\delta_i\) to the displayed input. If
\(m=(m_i)\) is the usual \(g\)-coordinate, then
\(\theta_i=m_i/\delta_i=d_i m_i/M\). One
never identifies a wall degree with its Hamiltonian monomial after
losing radical vectors.

We shall need, for each B and H, a group element R at this cutoff
having: (i) every generic \([X_n]\log R_0(\theta)\ne0\) has
\(\operatorname{prim}(n)\) an \(A(B)\)-root; (ii) its inputs on every
simple ray equal the complete simple-ray inputs of \(C_B\); (iii) a nonzero mixed
\(I_n(R)\) requires connected supp n and \(n_i\le\min(P_i,N_i)\) for all
i, with \(P_i=\sum_j[b_{ij}]_+n_j\) and \(N_i=\sum_j[-b_{ij}]_+n_j\).
We use only (i)--(iii); equality of \(R\) and \(C_B\) is not assumed.
Section 3 constructs it independently of the sought theorem.

\section{3. A directed-girth reference and an acyclic finite-field
check}\label{a-directed-girth-reference-and-an-acyclic-finite-field-check}

Put \(M=\operatorname{lcm}_i d_i\), \(a_i=M/d_i\). Use a first fiber
over i indexed by t mod \(a_{i}\). For each \(i\to j\) (by convention
\(b_{ij}<0\)), let \(g=\gcd(a_i,a_j)\). For \(s\in\mathbb Z/a_i\) and
\(t\in\mathbb Z/a_j\) satisfying \(s\equiv t\pmod g\), put
\(m=|b_{ij}|g/a_i\) arrows \((i,s)\to(j,t)\), and otherwise none.
Integrality of m is the coprime consequence of \(a_jb_{ij}=-a_ib_{ji}\).
For each fixed target in j-fiber the i-column-margin is \(|b_{ij}|\),
and the reverse margin is \(|b_{ji}|\). Take \(L>\max(H,2)\) layers mod
L and replace each directed arrow \(u\to v\) by \((u,l)\to(v,l+1)\) with
its multiplicity for every l. This preserves those one-sided margins,
has no internal fiber arrows and has no directed cycles of length
\(\le H\). Translation of all first coordinates and independent common
layer translation generate a finite symmetry group transitive on each
fiber \(E_i\) of size \(K/d_i\), \(K=LM\). The quantifiers are
\(\forall H\,\exists Q_H\). Nothing requires this static cover to
commute with any cluster mutation or to be independent of H; it need not
be a global cluster unfolding. Denote the ordinary skew matrix upstairs
by Q, entries positive for arrows \(j\to i\), and let \(\pi\) sum
coordinates in each fiber. Ordinary height is preserved exactly.

Let \(C_Q\) be the ordinary classical canonical group element. By
uniqueness of its inputs it is invariant under the finite symmetry. On
unnormalized sums over degree orbits in the \textbf{invariant} Lie algebra define
\(\Phi(\sum_{v\in O}X_v)=|O|X_{\pi v}/K\). For two independent uniform
orbit members v,w the expected coordinates over color i are
\((\pi v)_i/|E_i|\), and the signed total ij-incidence is
\(|E_j|b_{ij}\). Thus the expected \(Q(v,w)\) equals
\(\Omega(\pi v,\pi w)/K\). Every summand in their double bracket
projects to the same grade, proving \(\Phi[U,V]=[\Phi U,\Phi V]\). This
assertion neither applies to individual noninvariant monomials nor
carries over to the quantum commutator. For
\(\widetilde\theta=\pi^*\theta\) all sign factors are invariant by
uniqueness, and \(\Phi\) preserves their signs or sends terms to zero.
Hence for \(R=\Phi(C_Q)\),
\[[X_n]\log R_0(\theta)=\frac1K\sum_{\pi v=n}[X_v]\log(C_Q)_0(\widetilde\theta).\]
A nonzero sum only forces one contributing exact upstairs term, not an
individual generic upstairs wall or the upstairs root status of its
grade. At any contributing v put \(J=\operatorname{supp}v\). Quotient by
degrees involving a vertex outside J. This quotient sends \(C_Q\) to
\(C_{Q_J}\): the weight \(p_Q(w)\) restricts to \(p_{Q_J}(w)\) for each
surviving w, so its inputs and signed factors are the correct ones. The
same naturality preserves the desired v coefficient at the
\textbf{given} \(\widetilde\theta|_J\); this weight can be singular. J
has at most H vertices so the induced quiver is acyclic.

Write \(m_{ij}\) for the multiplicity of the arrow \(i\to j\).
Here is an elementary check that a nonzero classical coefficient in this
acyclic case gives an actual semistable object of dimension v at the
very same weight, even if the skew matrix is singular. In the positive
associative quantum torus over \(\mathbb Q(t)\) let
\(X_a*X_b=t^{Q(a,b)}X_{a+b}\) and \(q=t^2\). Give each simple the
logarithmic input
\(L_i=\sum_{k\ge1}\frac{(-1)^{k-1}t^k}{k(t^{2k}-1)}X_{ke_i}\).
Sign-factorization and I-coordinate triangular uniqueness work
identically with the commutator. The all-objects twisted mass of
finite-dimensional ordinary \(F_{q}\) representations of the given
quiver is
\[S=\sum_z\frac{t^{\sum_i z_i+\sum_{i\to j}m_{ij}z_i z_j}}{\prod_i\prod_{1\le k\le z_i}(q^k-1)}X_z.\]
For each prime q it counts objects by
\(t^{e(z,z)}/|\operatorname{Aut}|\) with e the arrow Euler form. To see
the formula, write \(E(z)=\sum_{i\to j}m_{ij}z_i z_j\). There are
\(q^{E(z)}\) choices of arrow matrices, while
\(|\operatorname{GL}_{z_i}(q)|=q^{z_i(z_i-1)/2}\prod_{k=1}^{z_i}(q^k-1)\).
Multiplication by \(t^{e(z,z)}\) leaves numerator exponent
\(\sum_i z_i+E(z)\), as displayed. Write
\(f_i=\sum_{k\ge0}\frac{t^kX_{ke_i}}{\prod_{j=1}^{k}(q^j-1)}\); its
ordinary logarithm is \(L_{i}\) by \(f_i(qX_i)=(1+tX_i)f_i(X_i)\).
Because \(Q_{J}\) is acyclic, S is the product of \(f_{i}\) in any
reverse topological order (sinks first): each \(i\to j\) cross term
acquires \(t^{Q(e_j,e_i)z_i z_j}=t^{m_{ij}z_i z_j}\). Its input is zero
in every mixed degree w. To see this quotient to supp w. If edgeless,
the logs add and have only pure terms. Otherwise pick a nonisolated
source i in a component with arrows, arrange its \(f_{i}\) at the right
end. Writing \(s(\alpha),t(\alpha)\) for the tail and head of an arrow
and counting parallel arrows separately, one has
\[
 p(w)_i=
 \sum_{\alpha:\,t(\alpha)=i} w_{s(\alpha)}
 -\sum_{\alpha:\,s(\alpha)=i} w_{t(\alpha)}<0 .
\]
Indeed the first sum is zero at this source of the induced support,
whereas the second is positive. Its entire
factor is in \(G_-(p(w))\) and disappears from the neutral factor; all
remaining terms have no i coordinate. Its pure inputs are the simple
\(L_{i}\). By triangular uniqueness S is exactly the acyclic canonical
quantum element.

For classical specialization set \(t=\exp(\hbar/2)\), \(Y_n=X_n/\hbar\).
The bracket of \(Y_{a}\),\(Y_{b}\) has coefficient
\(2\sinh(\hbar Q(a,b)/2)/\hbar\), regular and reducing to \(Q(a,b)\),
and \(L_{i}\) in the Y-basis reduces to the ordinary dilogarithm
\(H_{i}\) with \(d_i=1\). Regular BCH and the triangular recursion imply
the local canonical quantum and classical \emph{log} coefficients match
under this specialization in the Y-basis. Thus a nonzero classical
v-term implies a nonzero rational quantum \(X_{v}\) term; it is nonzero
at \(t=\sqrt q\) for all sufficiently large primes q.

Compare {[}Re, Proposition 2.5 and Lemma 4.7{]} for integral weights.
The middle factor of S at any \(\theta\) is the twisted mass of the
zero-slope semistable representations. Indeed the finite HN filtration
at slope \(\theta(w)/h(w)\) gives a unique subobject flag of strictly
decreasing semistable slopes. The finite Hall multiplication with the
subobject class on the left counts it. The extension groupoid with fixed
endpoint isomorphism classes has mass
\(|\operatorname{Ext}^1(B,A)|/(|\operatorname{Hom}(B,A)|\,|\operatorname{Aut}A|\,|\operatorname{Aut}B|)\).
Multiplying by the integration weights relative to the two endpoint
masses gives \(t^{e(a,b)+e(b,a)}q^{-e(b,a)}\); this equals
\(t^{Q(a,b)}\) because the groupoid mass of extensions of the quotient B
by the subobject A contributes
\(|\operatorname{Ext}^1(B,A)|/|\operatorname{Hom}(B,A)|=q^{-e(b,a)}\)
and \(e(a,b)-e(b,a)=Q(a,b)\). Across all slopes this gives
\(S_+S_0S_-\), hence the three factors by uniqueness. A nonzero degree-v
term in log \(S_0\) implies some semistable object of exactly dimension
v: any nonzero product term is a list of semistable objects with total
v, whose direct sum remains semistable: for any subobject, its intersection
with the first summand and its image in the remaining summands have
nonpositive weight, so the subobject also has nonpositive weight. This
is existence only, not
positivity of logs.

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  At a generic target \(\theta\) on \(n^\perp\) take any indecomposable
  direct summand of this object, with dimension w. It and its complement
  are subobjects of a zero-slope semistable, so \(\theta(\pi w)=0\).
  Thus \(\pi w\) is positive on the n-ray. Ordinary
  \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0056/PPN356556735_0056.pdf}{Kac
  1980, §2.4 Theorem 1(a)} gives that w is an ordinary positive root
  already over the finite field. Embed it into the full ordinary Q
  Cartan by zero padding. The blockwise commuting simple reflections
  \(\widehat S_i\) satisfy \(\pi\widehat S_i=s_i\pi\) by the
  signed-column margins and no intrafiber edges. Whenever a positive
  projected vector has more than one supported color, reflect at any
  positive A-row; the upstairs root retains a positive coordinate
  outside that fiber, hence remains positive, while the projected height
  decreases. If supported on one fiber, upstairs connected support and
  the absence of intrafiber edges force a single simple. Otherwise the
  terminal vector is positive, connected (image of a connected root
  support with no fictitious interblock edge) and has A-row evaluations
  \(\le0\); it is in the usual fundamental imaginary region. Undo the
  reflections. This proves \(\pi w\) is a root;
  \(\operatorname{prim}(\pi w)\) is a root too by the same Weyl
  reduction for integral vectors on an imaginary ray, and real roots are
  primitive. No claim is made that the original contributing singular
  term v itself is a root.
\item
  Quotient the upstairs canonical algebra to \(E_i\). That full
  subquiver is edgeless, so its canonical log is just the sum of unit
  simple dilogs. \(\Phi\) multiplies by \(|E_i|/K=1/d_i\) along the
  i-axis, giving the correct complete simple input (or compute directly
  at the attractor after the quotient).
\item
  If \(I_n(R)\ne0\) at a mixed n, choose generic \(\theta\in n^\perp\)
  sufficiently near \(p(n)\) preserving all strict signs. The preceding
  exact local construction provides an actual semistable ordinary
  representation of dimension v and \(\pi v=n\). If \(\theta_i>0\) there
  can be no subobject supported at a single i-sheet, so the outgoing
  aggregate at that sheet is injective. Summing the dimension
  inequalities over its fiber (set omitted coordinates to zero) gives
  \(n_i\le N_i\). If \(\theta_i<0\) no quotient at such a sheet is
  possible, so the incoming aggregate surjects, giving \(n_i\le P_i\).
  The identity \(p(n)_i=d_i(P_i-N_i)\) gives the sign of \(P_i-N_i\),
  hence in each case this gives the smaller bound. At equality choose
  \(\theta_i\) nonzero, possible since n is mixed. Root-ray property (i)
  guarantees connected support. This proves all three claimed reference
  properties. In fact a disconnected support can also be discarded by
  common sign-zero summand reasoning.
\end{enumerate}

\section{4. One scaled marked vertex per mixed strong integer
degree}\label{one-scaled-marked-vertex-per-mixed-strong-integer-degree}

Call a mixed positive integral degree \(u\) \emph{strong} if its support
is connected and \(u_i\leq\min(P_i(u),N_i(u))\) for every old vertex \(i\).
This predicate is independent of the height cutoff. Fix the finite list
\(U=\{u:u\text{ is strong and }h(u)\leq H\}\). Introduce one vertex per \(u\), \(Te_{a_u}=u\),
and keep \(Te_i=e_i\) on old labels. \(D'\) is D on originals and 1 at
marks; \(\Omega'=T^*\Omega\), \(B'=(D')^{-1}\Omega'\) integral. Let
\(C'\) be the canonical \textbf{classical} element of this genuine
auxiliary skew-symmetrizable seed. For \(\lambda_u\in\mathbb Q\) define
the positive-degree Lie homomorphism
\[\Phi_\lambda(X_z)=\left(\prod_{u\in U}\lambda_u^{z_{a_u}}\right)X_{Tz},\]
allowing zero \(\lambda\) with \(0^0=1\). For every z,
\(h(Tz)\ge h(z)\); source degrees \(>H\) are killed after mapping to
target height H, while source degrees \(\le H\) with \(h(Tz)>H\) are
sent to zero. Thus the map descends to these common finite-height
quotients; no infinite fibers or negative dimensions occur. Exact
pullback gives the Lie identity; it will in general be noninjective.
Sign-factor uniqueness gives
\((\Phi_\lambda C')_0(\theta)=\Phi_\lambda(C'_0(T^*\theta))\). For
\(Tz=n\), the source attractor \(p'(z)=\Omega'(-,z)\) equals
\(T^*p(n)\). Put \(\chi_\lambda(z)=\prod_{u\in U}\lambda_u^{z_{a_u}}\)
and write \(I'_z\) for the input coordinate in the enlarged seed.
Applying the Lie map to the logarithm of the middle factor gives
\[
 I_n(\Phi_\lambda C')
 =\sum_{\substack{z>0\\Tz=n}}\chi_\lambda(z) I'_z(C').
\]
Here \(z>0\) denotes a nonzero degree with nonnegative coordinates.
The prescribed local inputs \(I'_z(C')\) vanish off all coordinate
axes. The surviving original-axis terms give \(I_n(C_B)\); a marked
axis contributes only at \(z=ke_{a_u}\), hence only when \(ku=n\).
Consequently
\[I_n(\Phi_\lambda C')=I_n(C_B)+\sum_{u\in U,\,k\in\mathbb Z_{>0},\,ku=n} \ell_k\lambda_u^k,\qquad \ell_k=\frac{(-1)^{k-1}}{k^2}.\]
Set \(\lambda_n\) at each \(n\in U\) in order of height by subtracting
the \(k\ge2\) previously fixed terms from \(I_n(R)-I_n(C_B)\) and
dividing by \(\ell_1\). The row bounds are homogeneous and positive multiples preserve support:
if \(u\in U\), \(k\geq1\), and \(h(ku)\leq H\), then \(ku\in U\).
Thus outside \(U\) no marked axis contributes in any retained degree;
Section 3 excludes a mixed reference input there. The prescribed inputs
match in every degree through \(H\), including those with zero defect. Thus \(\Phi_\lambda C'=R\) and \(\Phi_0C'=C_B\). These
signed scalars are weights of formal monomials, not multiplicities of
representations or negative vertex dimensions. This uses no polynomial
interpolation or large-rank grid.

For any actual positive root z of \(A'=A(B')\) meeting a mark, \(Tz\) is
an \textbf{imaginary} \(A(B)\) root. To verify, form the integral GCM
\(A^*\) by replacing each old-to-mark entry \(-|(Bu)_i|\) with
\((Au)_i\) and its reverse by \(d_i(Au)_i\), leaving all other entries
unchanged. The row min bound gives \((Au)_i=2u_i-P_i-N_i\le-|P_i-N_i|\),
hence \(A^*\le A'\) off diagonal and \(D'\) symmetrizes it. The positive
Chevalley--Serre algebra for \(A^*\) surjects grade-preservingly onto
that for \(A'\) (the larger target Cartan entry imposes the stronger
iterated-adjoint relation). In particular z is an \(A^*\)-root.
Repeatedly reflect at an old row with strictly positive
\(A^*\)-evaluation. The marked coordinate persists, so each root stays
positive, and the sum of old coordinates falls by a positive integer.
Along each such reflection T intertwines with the corresponding ordinary
old \(A(B)\) reflection by the exact choice of the \(A^*\) row. At the
terminal root \(z'\) the vector \(Tz'\) has all A-evaluations
nonpositive. Its support is connected: each occupied mark is replaced by
a connected true old support, an old-to-mark edge \((Au)_i<0\) attaches
to that support, and a mark-to-mark edge \(\Omega(u,v)\ne0\) requires a
real old edge between the two supports. Its positive vector lies in the
fundamental imaginary region, and conjugating back proves the assertion.
The marks may be linearly dependent; no injectivity is used. Exact
graded details appear separately in Section 6.5.

\section{5. Uniform height induction and the genuine
c-facet}\label{uniform-height-induction-and-the-genuine-c-facet}

Induct over H simultaneously for \textbf{all} finite ranks and matrices:
every generic nonzero degree-n local log term of \(C_{B}\) with
\(h(n)\le H\) has \(\operatorname{prim}(n)\) a positive \(A(B)\)-root.
Height 1 is immediate. If \(h(n)=H\) and \(\operatorname{prim}(n)\) is
not a root, property (i) gives \([X_n]\log R_0(\theta)=0\). Suppose the
corresponding \(C_{B}\) term were nonzero. Subtracting
\(\Phi_\lambda-\Phi_0\) on the local logs therefore forces some exact
\(Tz=n\) with a positive mark to have \([X_z]\log C'_0(T^*\theta)\ne0\).
Although \(T^*\theta\) can be singular, in the source box below z every
neutral positive charge maps onto the n-ray; their mutual brackets
vanish because \(\Omega'=T^*\Omega\). The sign-refinement argument now
preserves this \textbf{exact} z term after a small generic perturbation
in \(z^\perp\). Terms outside the z-box cannot affect its coefficient,
so the finite induction statement at ordinary height \(h(z)\) applies.
Each marked image has height at least \(2\); hence \(h(z)<H\). Its
primitive part is therefore a source root; by the \(A^*\) construction
its image lies on an ambient imaginary root ray. Since that image is
parallel to n, \(\operatorname{prim}(n)\) must be a root after all: its
integral primitive vector can follow the same Weyl word into the
fundamental region because the Weyl matrices are integral unimodular and
all positivity/row signs and support are unchanged by positive
rescaling. This is the contradiction. This is an induction on total
ordinary height, not on rank or on the number of times one mutates. It
never asserts a nonprimitive log harmonic must itself be a root.

\textbf{Endpoint: read the primitive coefficient before truncating the
action.} Assume first that \(B\) is nonsingular. We spell out the
two monomial conventions. Let
\(N^\circ=\bigoplus_i\mathbb Z\delta_i e_i\), with \(\delta_i=M/d_i\)
as in Section 2, and \(M^\circ=\operatorname{Hom}(N^\circ,\mathbb Z)\).
Nakanishi's map \(p^*:N\to M^\circ\) is determined by
\(p^*(v)(w)=\{w,v\}=\Omega(w,v)/M\) for \(w\in N^\circ\);
as a real functional it is our \(p(v)/M\).
In the basis \(e_i^*/\delta_i\) of \(M^\circ\), its coordinate column
is \(Bv\), since \(p^*(v)(\delta_i e_i)=(Bv)_i\).
Write \(y^v\) for the formal monomial of degree \(v\) in the completed
positive monoid algebra \(\mathbb Q[[N_{\geq0}]]\);
\(x^m\) denotes the exponent-\(m\) monomial in the dual-lattice
wall-function algebra, and \(\widehat y^v=x^{p^*(v)}\).
Thus the hat changes the exponent lattice, not the vector \(v\).

For a seed \(t\), let \(G_t\) be its principal \(g\)-matrix, let \(\sigma(G_t)\) be the cone spanned by its columns, and let \(\sigma_j(G_t)\) be the face spanned by all but the \(j\)th column. A dual-lattice point with usual coordinates \(m=(m_i)\) corresponds to \(\theta(e_i)=m_i/\delta_i\).

We record the comparison of the two wall languages in the present
nonsingular case. Let \(n\) be primitive and let a normalized wall
function satisfy
\[\log f=\sum_{k\ge1} b_k x^{kp^*(n)}.\]
The corresponding element in Nakanishi III's completed group is
\[g_{n,f}=\exp\!\left(\delta(n)\sum_{k\ge1}\frac{b_k}{k}X^{\mathrm{Nak}}_{kn}\right).\]
Indeed the \(x\)-representation sends \(X^{\mathrm{Nak}}_{kn}\)
to the derivation taking \(x^m\) to
\(k\langle n,m\rangle x^{m+kp^*(n)}\). Since
\(\langle n,p^*(n)\rangle=0\), the derivation annihilates each
\(x^{kp^*(n)}\); exponentiation sends \(x^m\) to
\(x^m f^{\delta(n)\langle n,m\rangle}\), the normalized wall action
of {[}NII, Definition 5.12{]}. Reversing the crossing replaces the
group element by its inverse. Nonsingularity makes \(p^*\) injective;
it identifies the positive degree monoid with \(P=p^*(N_{\ge0})\)
and preserves the corresponding completion filtration. The completed
\(x\)-representation is faithful {[}NIII, Proposition 1.9{]}. Thus
equal path-ordered wall actions, including consistency around loops,
lift to equal group elements. For the initial wall
\(1+x^{p^*(e_i)}\), the lifted element is \(\Psi[e_i]^{\delta_i}\).
Lift the particular consistent cluster diagram of {[}NII, Theorem 5.27{]}.
Its other walls are outgoing by part (b), and the lifting preserves
their supports and incoming or outgoing status. Thus the lifted diagram
has exactly the initial incoming elements above. The cited uniqueness
of cluster scattering diagrams {[}NIII, Definition 3.11, Lemma 3.8,
Theorems 3.10 and 3.12{]} identifies its equivalence class with that
of the canonical element defined in Section 2.

For a seed \(t\), the facet \(\sigma_j(G_t)\) of its \(g\)-cone
opposite the \(j\)th generator has primitive positive normal
\(n=|c_j|\) (the principal \(C_t\) is unimodular) and ordinary wall
function \(1+\widehat y^n\) by
\href{https://arxiv.org/pdf/2103.16309\#page=55}{Nakanishi II, Example
5.16(b)}. By \href{https://arxiv.org/pdf/2103.16309\#page=67}{Definition
6.12 and Theorem 6.13(a)} this is an \textbf{essential wall}: in a
representative equivalent to the full consistent diagram it is present
and every other wall meets this facet in dimension less than \(r-1\).
The relative interior of the facet is open in \(n^\perp\). Every
lower-dimensional intersection just described is contained in a proper
linear subspace of \(n^\perp\), since the wall supports are convex
polyhedral cones. Also exclude \(n^\perp\cap a^\perp\) for every
lattice vector \(a\in N\setminus\mathbb Q n\), including vectors of mixed
sign. Each intersection is a proper subspace of \(n^\perp\). There are
only countably many walls and lattice vectors, and a countable union of
proper subspaces cannot cover the nonempty relative interior: each has
zero relative Lebesgue measure in positive dimension, and there is no
proper nonempty subspace in dimension zero. Choose \(\theta\) outside
this union. Since \(n\) is primitive,
\(\ker(\theta)\cap N=\mathbb Z n\). Thus \(n^\perp\) is the unique
rational hyperplane containing \(\theta\), as required by
\href{https://arxiv.org/pdf/2111.00800\#page=20}{Nakanishi III,
Definition 2.8}. This full generality implies the finite-height condition
of Section 2; no neighborhood common to all cutoffs is required. Thus the intrinsic local element is the actual simple binomial
wall automorphism, not an arbitrary member of a collection whose factors
might cancel. With \(X_w^{\mathrm{Nak}}\) denoting Nakanishi's Lie
generator, set
\[
 \Psi[n]=\exp\!\left(\sum_{k\ge1}
 \frac{(-1)^{k-1}}{k^2}X^{\mathrm{Nak}}_{kn}\right).
\]
This is \href{https://arxiv.org/pdf/2111.00800\#page=12}{Nakanishi III,
Definition 1.10, (1.50)}; the normalization exponent is not included in
this definition. The group element for the wall with its positive
normal (before choosing a crossing orientation) is \(\Psi[n]^{\delta(n)}\),
from
\href{https://arxiv.org/pdf/2103.16309\#page=53}{II Example 5.13(b),
equation (5.20), and Definition 5.12} and
\href{https://arxiv.org/pdf/2111.00800\#page=13}{III Proposition 1.12,
§2.3--2.4}; at a general point it agrees with the neutral factor by
\href{https://arxiv.org/pdf/2111.00800\#page=28}{III Lemma 2.11 and Proposition 2.19,
equation (2.43)}. The exponent is the least positive rational \(\delta\)
with \(\delta n\in N^\circ=\bigoplus_i\mathbb Z(M/d_i)e_i\), hence
\(\delta(n)=M/\gcd_i(d_in_i)=M/d_j\) by \(G^TDC=D\) and unimodularity of
the principal \(g\)-matrix \(G\); compare {[}NII, Proposition 2.3(a){]}. Rescaling the generators as in Section
2, namely \(X_w^{\mathrm{Nak}}\mapsto X_w/M\), gives
\[
 [X_n]\log (C_B)_0(\theta)=\delta(n)/M=1/d_j\ne0 ,
\]
where \((C_B)_0(\theta)\) is the middle sign factor of the canonical
element defined in Section 2. Reversing an oriented crossing inverts it.

For clarity, the normalized \(x\)-action of \(\Psi[n]^{\delta(n)}\)
multiplies \(x^m\) by
\((1+x^{p^*(n)})^{\langle\delta(n)n,m\rangle}\), whereas its
\(y\)-action multiplies \(y^v\) by
\((1+y^n)^{\delta(n)\{n,v\}}\). Here the first exponent is evaluation
of the dual vector \(m\) at \(\delta(n)n\in N^\circ\). These formulas
agree on \(m=p^*(v)\) for \(v\in N_{\geq0}\), that is, on the monoid \(P=p^*(N_{\geq0})\). We compare the full completed actions first:
\href{https://arxiv.org/pdf/2111.00800\#page=11}{Nakanishi III,
Propositions 1.8 and 1.9} give faithfulness of the \(y\)- and
\(x\)-representations, respectively, under the present nondegeneracy
assumption. Equivalently choose \(v\ge0\) with \(\Omega(n,v)\ne0\)
(some simple v works by nonsingularity) and read the first nontrivial
action on \(y^v\) through order \(h(n)+h(v)\), or higher. The
\(y^{n+v}\) term is killed in a module truncated already at \(h(n)\);
never infer nonvanishing from that insufficient truncation. \textbf{Only
after} recovering the abstract log coordinate do we reduce the group
element to degree \(H=h(n)\). The coordinate at n is retained there, as
required by the preceding induction. If an identification uses
nonsingularity, apply it to the mutable double
\(\left(\begin{array}{cc}B&I\\-I&0\end{array}\right)\), symmetrizer
\(\operatorname{diag}(D,D)\), and mutate only old labels. Its old
columns are \((c,0)\) by the principal mutation recurrence; the double
is invertible. A root supported on old labels is a root of the fixed
original Cartan by the ordinary parabolic embedding/restriction (the
positive Lie algebra in such degrees uses only old Chevalley generators
and old Serre relations): in the free positive Lie algebra, the ideal
generated by a relation containing a new generator has positive new
multidegree, so its intersection with the old-only subalgebra is zero.
The remaining defining relations are exactly the old Serre relations. Negatives follow by symmetry. This is the
entire candidate deduction.

\section{6. Details of the finite-height
arguments}\label{details-of-the-finite-height-arguments}

This section expands the finite combinatorial parts of the proposed
proof. All arguments are at a fixed finite cutoff H. Only the truncations
of a fixed canonical element \(C_B\) are passed to an inverse limit. The
height-dependent reference elements, covers, and marked sets need not be
compatible as \(H\) varies.

\subsection{6.1. Triangular factorization and local
refinement}\label{triangular-factorization-and-local-refinement}

For any weight \(\theta\), partition the homogeneous Lie algebra as a
vector space into the positive, zero and negative \(\theta\)-subspaces.
Each is a Lie subalgebra. The ordered multiplication map from their
three BCH groups to the full group is bijective. Indeed, at height
\(k\), once terms of height less than \(k\) have been chosen, the
unknown height-\(k\) terms enter the logarithm of the product only as
their sum. Each degree belongs to exactly one sign class, so its unknown
coefficient is determined uniquely. The same argument is natural for any
Lie homomorphism that maps each source homogeneous degree to a single
target degree (possibly sending the homogeneous component to zero),
preserves the three sign classes under the chosen weights, and descends
to the finite quotients. In particular, it applies after regrading by
\(T\); equality of ordinary source and target heights is not required.

The same height-by-height calculation shows that the coordinate
\(I_n(g)\) is the degree-\(n\) coefficient of \(\log g\) plus a
polynomial in coefficients of height less than \(h(n)\). The map sending
\(g\) to its family of \(I\)-coordinates is therefore a triangular
polynomial bijection. This remains true when \(\Omega\) is degenerate:
degrees are never identified modulo its radical.

For the refinement statement, let \(\theta_0=p(n)\). In the
\(\theta_0\)-neutral subalgebra, projection onto degrees on the
\(n\)-ray is a Lie homomorphism to an abelian algebra. For if \(a+b=kn\)
and \(\theta_0(a)=0\), then \[\Omega(a,b)=k\Omega(a,n)-\Omega(a,a)=0.\]
Choose a small perturbation \(\theta\in n^\perp\) which does not reverse
any of the finitely many strict signs at the chosen cutoff. Refactor the
old neutral group into positive, neutral and negative \(\theta\)-parts
and absorb the positive and negative pieces into the corresponding old
sign factors. Their projections to the \(n\)-ray vanish. Thus the
degree-\(n\) coefficient of the neutral logarithm is unchanged. Choosing
\(\theta\) outside the finitely many nonparallel hyperplanes gives the
required generic weight. Nothing in this argument requires \(p(n)\) to
be nonzero.

\subsection{6.2. The directed-girth cover and invariant
projection}\label{the-directed-girth-cover-and-invariant-projection}

Put \(a_i=M/d_i\). For \(i\to j\), let \(g=\gcd(a_i,a_j)\), \(a_i=gp\)
and \(a_j=gq\), with \(p\) and \(q\) coprime. Skew-symmetrizability
gives \(a_j|b_{ij}|=a_i|b_{ji}|\), so \(p\) divides \(|b_{ij}|\). The
prescribed multiplicity is \(|b_{ij}|/p\). Each target sheet has \(p\)
compatible source labels and hence exactly \(|b_{ij}|\) incoming arrows
from the \(i\)-fiber. Each source sheet has \(q\) compatible target
labels and hence exactly \(|b_{ji}|\) outgoing arrows to the
\(j\)-fiber. Advancing the layer coordinate by one on every arrow
implies that the length of every directed cycle is a positive multiple
of \(L\). Therefore every induced subquiver on at most \(H\) vertices is
acyclic. Simultaneous translation of the first coordinates and
simultaneous translation of the layers preserve the arrows and act
transitively on each fiber. No claim about compatibility of this cover
with mutation is used.

Let \(f_i=K/d_i\) be the cardinality of the \(i\)-fiber. Let \(U\) and
\(V\) be orbit sums, with uniformly and independently chosen
representatives \(v\) and \(w\). Their expected coordinates at a sheet
of color \(i\) are \((\pi v)_i/f_i\) and \((\pi w)_i/f_i\). The signed
incidence in the block \((i,j)\) is \(f_jb_{ij}\), and hence
\[\mathbb E\,Q(v,w)=\sum_{i,j}\frac{(\pi v)_i}{f_i}f_j b_{ij}\frac{(\pi w)_j}{f_j}=\frac{\Omega(\pi v,\pi w)}K.\]
The bracket of the two orbit sums counts all ordered pairs. Consequently
applying the map with scale \(1/K\) to this bracket gives the bracket of
the two projected orbit sums. This proves the Lie identity on the
invariant subalgebra, even though the two coordinates of an individual
representative need not be independent. The scale is essential. Sign
factorization is preserved because
\(\widetilde\theta(v)=\theta(\pi v)\), and its uniqueness implies that
all three factors of an invariant element are invariant.

For an exact contributing upstairs degree \(v\), quotient the positive
algebra by all degrees involving a vertex outside
\(J=\operatorname{supp}(v)\). This is a Lie quotient since nonnegative
degrees cannot lose an outside coordinate under addition. The input at
any surviving degree \(w\) is computed at \(p_Q(w)\) restricted to
\(J\), exactly \(p_{Q_J}(w)\). By triangular uniqueness the image of the
upstairs canonical element is the canonical element of the induced
subquiver \(Q_J\). Sign-factorization at the prescribed weight also
commutes with the quotient. Here \(|J|\le h(v)\le H\), and \(Q_J\) is
acyclic. In particular the coefficient is retained at the original,
possibly singular, weight; it is not replaced by a generic upstairs
coefficient.

\subsection{6.3. The finite-field semistability
implication}\label{the-finite-field-semistability-implication}

Write \[e(a,b)=\sum_i a_i b_i-\sum_{i\to j}m_{ij}a_i b_j.\] Then
\(e(a,b)-e(b,a)=Q(a,b)\). Counting all representations of a fixed
dimension \(z\) over a field with \(q=t^2\) elements gives the mass
displayed in Section 3: the number of choices of arrow maps is
\(q^{\sum_{i\to j}m_{ij}z_i z_j}\), and division by the product of the
general linear group orders counts isomorphism classes with automorphism
weights. A reverse topological product of the simple generating
functions gives the same expression; for every arrow \(i\to j\) the
commutation factor is \(t^{m_{ij}z_i z_j}\).

For a mixed \(w\), restrict to its support. If that induced quiver has
no arrows, the simple factors commute and its logarithm has only
simple-ray terms. Otherwise choose a nonisolated source \(i\) and place
its simple factor last in a reverse topological order. Since
\(p(w)_i<0\), that factor belongs to the negative subgroup, and all
remaining factors have zero \(i\)-coordinate. Refactoring the latter and
absorbing the last factor into the negative subgroup shows that the
neutral factor has no coefficient in degree \(w\). Thus the all-object
mass has the prescribed mixed-zero and simple-ray inputs. Triangular
uniqueness identifies it with the acyclic quantum canonical element.

At any real weight \(\theta\), set \(\mu(a)=\theta(a)/h(a)\), and call a
nonzero representation semistable if every nonzero subrepresentation has
slope at most its own. Here the slope of an object means the slope of
its dimension vector. For real weights, choose among subobjects of
maximal slope one \(U\) of maximal dimension. If \(V\) has the same
maximal slope, the intersection has no larger slope; additivity for
intersection and sum shows that \(U+V\) also has maximal slope, so
maximal dimension forces \(V\subseteq U\). A subobject of the quotient
with slope at least \(\mu(U)\) would pull back to a subobject
contradicting maximal slope or maximal dimension. Recursion on dimension
gives a filtration by semistable quotients with strictly decreasing
slopes. For uniqueness, let \(0=M_0\subset M_1\subset\cdots\subset M_s=M\)
be any filtration with semistable quotients of strictly decreasing slopes
\(\mu_1>\cdots>\mu_s\). For any nonzero subobject \(W\), the successive
quotients of \(W\cap M_i\) inject into \(M_i/M_{i-1}\); each nonzero
quotient has slope at most \(\mu_i\). Their dimension-weighted average
is therefore at most \(\mu_1\), with equality only if \(W\subseteq M_1\).
As \(M_1\) itself has slope \(\mu_1\), it is exactly the unique maximal
subobject of maximal slope, namely \(U\). Induction on \(M/U\) proves
uniqueness of the entire filtration. Its finite Hall multiplication identity
factors the all-object mass in that order. With subobject \(A\) of
dimension \(a\) on the left and quotient \(B\) of dimension \(b\) on the
right, the exponent is seen directly from the two-term complex
\[
 \bigoplus_x\operatorname{Hom}_{\mathbb F_q}(B_x,A_x)
 \xrightarrow{\partial}
 \bigoplus_{\alpha:x\to y}\operatorname{Hom}_{\mathbb F_q}(B_x,A_y),
 \qquad (\partial f)_\alpha=A_\alpha f_x-f_y B_\alpha .
\]
The kernel consists exactly of representation maps \(B\to A\).
After splitting an extension at each vertex as vector spaces, its arrow
matrices are upper triangular blocks with off-diagonal entries in the
right-hand space. An arbitrary tuple of such entries gives an extension
because the quiver has no relations; changing the splittings changes
that tuple by a coboundary. Hence the cokernel is
\(\operatorname{Ext}^1(B,A)\). Rank--nullity gives
\(\dim\operatorname{Hom}(B,A)-\dim\operatorname{Ext}^1(B,A)=e(b,a)\).
The extension groupoid with endpoints fixed up to isomorphism has mass
\(
q^{-e(b,a)}/(|\operatorname{Aut}A|\,|\operatorname{Aut}B|)
\):
with endpoints identified, classes are indexed by
\(\operatorname{Ext}^1(B,A)\) and each has endpoint-fixing automorphism
group the additive group of \(\operatorname{Hom}(B,A)\); then divide by
both endpoint automorphism orders. Combining this with the integration
twist produces the quantum torus factor
\(t^{e(a,b)-e(b,a)}\). Hence the zero-slope semistable mass is precisely
the middle sign factor. This argument applies at singular \(\theta\) as
well.

A nonzero coefficient of \(\log S_0\) in degree \(v\) implies that one
summand in its formal logarithmic expansion is nonzero. The degrees in
that product are dimensions of zero-slope semistable objects and add to
\(v\); their direct sum is again semistable of dimension \(v\). This
conclusion does not require \(v\) itself to be the dimension of an
indecomposable representation or any positivity of logarithmic
coefficients.

Finally, with \(t=\exp(\hbar/2)\) and \(Y_n=X_n/\hbar\), the commutator
of \(Y_a\) and \(Y_b\) has coefficient
\[\frac{2\sinh(\hbar Q(a,b)/2)}{\hbar},\] which is regular at
\(\hbar=0\) and specializes to \(Q(a,b)\). The logarithm of each simple
quantum factor, expressed in the \(Y\)-basis, has constant term equal to
the corresponding classical dilogarithm input. The finite triangular
recursions and BCH polynomials commute with specialization, including
after neutral factorization. A nonzero classical coefficient therefore
comes from a nonzero rational quantum coefficient. For each fixed degree
and weight it survives evaluation at \(t=\sqrt q\) for all sufficiently
large primes \(q\), proving existence of the needed semistable
finite-field object.

\subsection{6.4. Projection of ordinary
roots}\label{projection-of-ordinary-roots}

For a related cyclic-automorphism folding statement, see Hubery {[}Hu,
Proposition 15{]}. The argument here is given directly for the finite
cover and the fiber projections used above.

Let \(w\) be the dimension vector of an indecomposable summand of the
semistable object at a target-generic weight. The summand and its
complement are both subobjects, so each has weight zero. Target
genericity implies that \(\pi w\) lies on the \(n\)-ray. The
finite-field direction of Kac's theorem says that \(w\) is a positive
root of the ordinary Cartan matrix upstairs. It remains a root after
zero padding to the full cover by the parabolic root-space embedding.

All simple reflections within an \(i\)-fiber commute. Let their product
be \(\widehat S_i\). The column-margin identities give
\(\pi\widehat S_i=s_i\pi\), where \(s_i\) is the simple reflection for
\(A(B)\). If a positive projected root occupies more than one color and
its \(i\)-th Cartan row evaluation is positive, apply \(\widehat S_i\).
At every intermediate reflection a positive coordinate outside the
\(i\)-fiber remains, so the reflected upstairs root cannot be negative.
The projected height drops by that positive row evaluation. The process
terminates. If only one color remains, connectedness of root support and
absence of edges inside a fiber force a single simple root. Otherwise
the terminal image is positive with connected support and all Cartan row
evaluations nonpositive, hence lies in the fundamental imaginary region.
The original projected vector is a root by applying the inverse Weyl
word.

If the projected root is a nonprimitive multiple, it cannot be real.
Apply the same integral Weyl word to the primitive point on its ray.
Positive rescaling does not change the sign of the coordinates or row
evaluations or the support, so that point also reaches the fundamental
imaginary region. It too is a root. These statements use the
fundamental-region description in Kac {[}Kac80, §1.3{]} and do not
assert that the original singular coefficient degree \(v\) is a root.

A finite-dimensional representation decomposes as a finite direct sum of indecomposables by repeatedly splitting decomposable summands; each split decreases their dimensions. At a single vertex the positive free Lie algebra on one Chevalley generator is one-dimensional, since its self-bracket is zero; its only positive root degree is therefore the simple degree.

\subsection{6.5. Marked comparison and the induction
box}\label{marked-comparison-and-the-induction-box}

For a marked vector \(u\), the two row inequalities give
\[2u_i-P_i-N_i\le-|P_i-N_i|,\] that is, \((Au)_i\le-|(Bu)_i|\). Thus the
replacement \(A^*\) has off-diagonal entries no larger than \(A'\). In
the positive Chevalley--Serre presentations {[}GK, Theorem 2{]}, the longer Serre relation
for \(A^*\) is a consequence of the shorter relation for \(A'\): apply
the same adjoint operator further times. Hence the defining ideal for
\(A^*\) is contained in that for \(A'\), and there is a
degree-preserving surjection from the positive algebra for \(A^*\) onto
that for \(A'\). Nonvanishing of the \(A'\) root space in degree \(z\)
forces nonvanishing of the \(A^*\) root space there. The direction of
this surjection is important.

For an old label \(i\), the replacement was designed so that
\((A^*z)_i=(ATz)_i\). Thus \(T\) intertwines the old simple reflections
of \(A^*\) with those of \(A\). If \(z\) meets a marked vertex, old
reflections leave at least one marked coordinate positive, and therefore
each reflected root stays positive. Whenever an old row evaluation is
strictly positive, reflection reduces the sum of old coordinates by a
positive integer. At termination all rows of \(A(Tz)\) are nonpositive.
To check connectedness, replace each occupied marked vertex by its
connected old support. An old--mark edge attaches to this support: if
the old vertex lies outside it, \((Au)_i<0\) forces a true old edge to
the support. A mark--mark edge has \(\Omega(u,v)\ne0\), so there is a
true old edge between the two supports. This proves connectedness of the
resulting support. The terminal image belongs to the fundamental
imaginary region, and undoing the old reflections proves the
root-replacement claim.

For the induction step retain only source degrees componentwise at most
the particular \(z\). The complementary degrees form an ideal. If \(a\)
and \(b\) in this box are neutral for \(T^*\theta\), target genericity
implies that \(Ta\) and \(Tb\) are both parallel to \(n\): their
positive images have height at most \(H\). Consequently
\(\Omega'(a,b)=\Omega(Ta,Tb)=0\). The neutral Lie algebra in this finite
box is therefore abelian. Choose \(\eta\in z^\perp\) arbitrarily near
the pulled-back weight, preserving every strict sign in the box and
avoiding every hyperplane in the full source lattice arising from a
positive degree of height at most \(h(z)\) not parallel to \(z\). Such
an \(\eta\) exists because the excluded finite collection consists of
proper hyperplanes of \(z^\perp\). Refine the old middle factor by
\(\eta\): its image in the box is abelian, so the degree-\(z\)
coefficient remains in the new neutral factor unchanged. The quotient
ensures that degrees outside the box cannot contribute to this
coefficient. The canonical element at the lower cutoff is the projection
of the higher-cutoff element, so the coefficient is available to the
induction at height \(h(z)\). This conclusion concerns the marked map
and must not be transferred to the cover projection. Since each mark has
image of height at least two, \(h(z)<h(Tz)=H\). Uniform induction over
all finite ranks is thus applicable to \(\operatorname{prim}(z)\), whose
image is a root on the \(n\)-ray. The primitive vector
\(\operatorname{prim}(n)\) is a root by the fundamental-region ray
argument above.

\sloppy

\section*{References and source guide}\label{references-and-source-guide}

{[}Hu{]} Andrew Hubery, \emph{Quiver representations respecting a quiver
automorphism: a generalisation of a theorem of Kac},
\href{https://arxiv.org/abs/math/0203195}{arXiv:math/0203195},
Lemma 14(2) and Proposition 15.

{[}MQ{]} Travis Mandel and Fan Qin, \emph{Bracelets bases are theta
bases}, \href{https://arxiv.org/abs/2301.11101}{arXiv:2301.11101},
Appendix A, Lemma A.5 and Theorem A.7.

{[}NS{]} Tomoki Nakanishi and Salvatore Stella, \emph{Diagrammatic
description of c-vectors and d-vectors of cluster algebras of finite
type}, Electronic Journal of Combinatorics 21 (2014), P1.3.
\href{https://arxiv.org/abs/1210.6299}{arXiv:1210.6299}; §2.3, p.~8;
§2.5.

{[}NII{]} Tomoki Nakanishi, \emph{Cluster algebras and scattering
diagrams, Part II: Cluster patterns and scattering diagrams},
\href{https://arxiv.org/abs/2103.16309}{arXiv:2103.16309}, Definitions
5.12 and 6.12, Examples 5.13(b), 5.16(b), Theorem 6.13(a).

{[}NIII{]} Tomoki Nakanishi, \emph{Cluster algebras and scattering
diagrams, Part III: Cluster scattering diagrams},
\href{https://arxiv.org/abs/2111.00800}{arXiv:2111.00800}, (1.8),
Proposition 1.12, Lemma 3.8 and Theorem 3.12.

{[}Kac80{]} Victor G. Kac, \emph{Infinite root systems, representations
of graphs and invariant theory}, Inventiones Mathematicae 56 (1980),
57--92,
\href{https://doi.org/10.1007/BF01403155}{DOI:10.1007/BF01403155}, §1.3
and §2.4, Theorem 1(a).

{[}Kac{]} Victor G. Kac, \emph{Infinite-Dimensional Lie Algebras}, 3rd
ed., Cambridge University Press, 1990, Chapter 5,
\href{https://doi.org/10.1017/CBO9780511626234}{DOI:10.1017/CBO9780511626234}.

{[}GK{]} Ofer Gabber and Victor G. Kac, \emph{On defining relations of
certain infinite-dimensional Lie algebras}, Bulletin of the American
Mathematical Society 5 (1981), 185--189,
\href{https://doi.org/10.1090/S0273-0979-1981-14940-5}{DOI:10.1090/S0273-0979-1981-14940-5},
Theorem 2 (over characteristic zero).

{[}Re{]} Markus Reineke, \emph{The Harder--Narasimhan system in quantum
groups and cohomology of quiver moduli},
\href{https://arxiv.org/abs/math/0204059}{arXiv:math/0204059},
Proposition 2.5 and Lemma 4.7.

{[}Br{]} Tom Bridgeland, \emph{Scattering diagrams, Hall algebras and
stability conditions},
\href{https://arxiv.org/abs/1603.00416}{arXiv:1603.00416}, version 4,
§11.7 (correction).

\end{document}